\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Exact Moment Condition for the Krishnapur-Sarkar Relative Anti-Concentration Inequality (arXiv:1612.09045)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 60G50, 60E15},
  pdfkeywords={anti-concentration, small-ball probability, essential least common denominator, sums of independent random variables, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{fourier_trials}{396}{%
  \ifstrequal{#1}{fourier_worst}{0.756}{%
  \ifstrequal{#1}{fourier_zeros}{48}{%
  \ifstrequal{#1}{heavy_factor_16}{2.4}{%
  \ifstrequal{#1}{heavy_factor_256}{13.0}{%
  \ifstrequal{#1}{heavy_factor_4096}{56.5}{%
  \ifstrequal{#1}{heavy_factor_65536}{230.9}{%
  \ifstrequal{#1}{heavy_gap}{0.008}{%
  \ifstrequal{#1}{heavy_high_16}{0.829}{%
  \ifstrequal{#1}{heavy_high_256}{0.949}{%
  \ifstrequal{#1}{heavy_high_4096}{0.987}{%
  \ifstrequal{#1}{heavy_high_65536}{0.997}{%
  \ifstrequal{#1}{heavy_low_16}{0.820}{%
  \ifstrequal{#1}{heavy_low_256}{0.945}{%
  \ifstrequal{#1}{heavy_low_4096}{0.985}{%
  \ifstrequal{#1}{heavy_low_65536}{0.995}{%
  \ifstrequal{#1}{heavy_rhs_16}{0.3375}{%
  \ifstrequal{#1}{heavy_rhs_256}{0.0727}{%
  \ifstrequal{#1}{heavy_rhs_4096}{0.0174}{%
  \ifstrequal{#1}{heavy_rhs_65536}{0.0043}{%
  \ifstrequal{#1}{lcd_demo}{3.33}{%
  \ifstrequal{#1}{skew_floor_12}{0.2384}{%
  \ifstrequal{#1}{skew_floor_192}{0.0610}{%
  \ifstrequal{#1}{skew_floor_48}{0.1214}{%
  \ifstrequal{#1}{skew_floor_768}{0.0305}{%
  \ifstrequal{#1}{skew_lcd_12}{0.3175}{%
  \ifstrequal{#1}{skew_lcd_192}{0.0794}{%
  \ifstrequal{#1}{skew_lcd_48}{0.1588}{%
  \ifstrequal{#1}{skew_lcd_768}{0.0397}{%
  \ifstrequal{#1}{skew_points}{100}{%
  \ifstrequal{#1}{skew_quarter_12}{0.2413}{%
  \ifstrequal{#1}{skew_quarter_192}{0.1687}{%
  \ifstrequal{#1}{skew_quarter_48}{0.1784}{%
  \ifstrequal{#1}{skew_quarter_768}{0.1629}{%
  \ifstrequal{#1}{skew_ratio_12}{0.751}{%
  \ifstrequal{#1}{skew_ratio_192}{0.766}{%
  \ifstrequal{#1}{skew_ratio_48}{0.764}{%
  \ifstrequal{#1}{skew_ratio_768}{0.765}{%
  \ifstrequal{#1}{skew_worst}{0.766}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{fourier_trials}{three hundred ninety-six}{%
  \ifstrequal{#1}{fourier_zeros}{forty-eight}{%
  \ifstrequal{#1}{skew_points}{one hundred}{%
  \textbf{[MISSING WORD: #1]}}}}%
}

\title[Krishnapur-Sarkar Anti-Concentration]{Exact Moment Condition for the Krishnapur-Sarkar Relative Anti-Concentration Inequality (arXiv:1612.09045)}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 19, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/arxiv-1612-09045-krishnapur-sarkar-anticoncentration}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Krishnapur and Sarkar (arXiv:1612.09045) conjectured a relative anti-concentration inequality for two linear forms in i.i.d. variables with any nondegenerate law. For $\alpha\ne0$ it bounds $\mathbb{P}(|\alpha\cdot X|\le|\beta\cdot X|)$ by a constant times $\|\beta\|/\|\alpha\|+1/\mathrm{LCD}(\alpha/\|\alpha\|)$, using the unit-direction essential least common denominator. We study the form with a free LCD level $\gamma$ and an extra term $e^{-c\gamma^2}$. It holds for a nondegenerate probability law if and only if the law has mean zero and finite second moment. Sodin proved it for symmetric sub-exponential laws. When it holds, the extra term is absorbed at $\gamma=K\sqrt n$ with $K\ge\tfrac12$. For every other nondegenerate law the bound fails at every $K>0$, whatever the positive constants. The density $\tfrac34|x|^{-5/2}$ on $|x|\ge1$ is an explicit symmetric counterexample. The proof puts a quadratic weight into a Fourier small-ball estimate. Lean 4 checks 5 of 5 main results and 2 supporting declarations (7 of 7 compared declarations) with standard axioms only. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-1612-09045-krishnapur-sarkar-anticoncentration}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Let $X=(X_1,\dots,X_n)$ have independent coordinates with a common law $\mu$ on the real line. We ask how often a linear form with small coefficients exceeds, in absolute value, one with large coefficients. Krishnapur and Sarkar~\cite{krishnapursarkar2018} conjectured that for every nondegenerate $\mu$, all $n\ge1$, every nonzero $\alpha\in\mathbb{R}^n$, and every $\beta\in\mathbb{R}^n$,
\begin{equation}\label{eq:conj}
  \mathbb{P}\bigl(|\alpha\cdot X|\le|\beta\cdot X|\bigr)\le C\,\frac{\|\beta\|}{\|\alpha\|}+\frac{C}{\mathrm{LCD}(\alpha/\|\alpha\|)} .
\end{equation}
The quantity $\mathrm{LCD}$ is the essential least common denominator of Rudelson and Vershynin~\cite{rudelsonvershynin2010}. It measures how far a unit vector must be scaled before it comes close to an integer point. The second term is needed for discrete laws, because $\alpha\cdot X$ may have an atom at zero.

In~\cite[Equation~(1)]{krishnapursarkar2018} the denominator is written $\mathrm{LCD}(\alpha)$, and the page-3 definition there obeys $\mathrm{LCD}_\gamma(r\alpha)=r^{-1}\mathrm{LCD}_\gamma(\alpha)$ for $r>0$. Read literally, the bound then fails even for random signs: with $\beta=0$, replacing $\alpha$ by $r\alpha$ and letting $r\to0$ leaves $\mathbb{P}(\alpha\cdot X=0)$ unchanged while $1/\mathrm{LCD}_\gamma(r\alpha)$ tends to zero. Theorem~7 there writes $\mathrm{LCD}_\gamma(\alpha/\|\alpha\|)$, as in~\eqref{eq:conj}. Dividing $\alpha$ and $\beta$ by $\|\alpha\|>0$ gives $a=\alpha/\|\alpha\|$ and $b=\beta/\|\alpha\|$, so we take $\|a\|=1$ from now on.

The conjecture places no moment condition on $\mu$. This paper determines exactly which laws satisfy the normalized inequality in its parameterized form.

\begin{definition}[Essential LCD and the parameterized inequality]
\label{def:lcd}
For a unit vector $a\in\mathbb{R}^n$ and $\gamma>0$, let
\[
  D_\gamma(a)=\inf\Bigl\{t>0:\mathrm{dist}(ta,\mathbb{Z}^n)\le\min\bigl(\gamma,\tfrac{t}{10}\bigr)\Bigr\}\in(0,\infty],
\]
with Euclidean distance and $1/\infty=0$. A probability law $\mu$ on $\mathbb{R}$ \emph{satisfies relative anti-concentration} if there are constants $C,c>0$, depending only on $\mu$, such that
\begin{equation}\label{eq:A}
  \mathbb{P}\bigl(|a\cdot X|\le|b\cdot X|\bigr)\le C\Bigl(\|b\|+\frac{1}{D_\gamma(a)}+e^{-c\gamma^2}\Bigr)
\end{equation}
for all $n\ge1$, all unit vectors $a\in\mathbb{R}^n$, all $b\in\mathbb{R}^n$ and all $\gamma>0$.
\end{definition}

For unit vectors $D_\gamma$ is the quantity $\mathrm{LCD}_\gamma$ of~\cite{krishnapursarkar2018}. The same paper notes that the choice $\gamma\asymp\sqrt n$ makes the exponential term irrelevant, which recovers~\eqref{eq:conj}. A law is \emph{nondegenerate} if it is not a point mass.

\begin{highlightbox}
\begin{theorem}[Exact moment condition]
\label{thm:main}
Let $\mu$ be a nondegenerate probability law on $\mathbb{R}$. Then $\mu$ satisfies relative anti-concentration~\eqref{eq:A} if and only if
\[
  \mathbb{E}X_1^2<\infty\quad\text{and}\quad\mathbb{E}X_1=0 .
\]
\end{theorem}
\end{highlightbox}

Three points refine the theorem. First, its sufficiency half rests on a small-ball estimate with a quadratic weight in a second linear form.

\begin{theorem}[Weighted small-ball estimate]
\label{thm:smallball}
Let $\mu$ be nondegenerate with $\mathbb{E}X_1=0$ and $\mathbb{E}X_1^2<\infty$. There are constants $C,c>0$, depending only on $\mu$, such that for all $n\ge1$, all unit vectors $a,v\in\mathbb{R}^n$ and all $h,\gamma>0$,
\begin{equation}\label{eq:B}
  \mathbb{E}\bigl[(1+(v\cdot X)^2)\mathbf{1}_{|a\cdot X|\le h}\bigr]\le C\Bigl(h+\frac{1}{D_\gamma(a)}+e^{-c\gamma^2}\Bigr).
\end{equation}
\end{theorem}

Second, the next two results take $\gamma=K\sqrt n$, the scale that recovers~\eqref{eq:conj}.

\begin{corollary}[The $\sqrt n$ scale]
\label{cor:absorb}
Let $\mu$ be nondegenerate with mean zero and finite second moment, and let $K\ge\tfrac12$. There is a constant $C>0$, depending only on $\mu$ and $K$, such that for all $n\ge1$, all unit $a\in\mathbb{R}^n$ and all $b\in\mathbb{R}^n$,
\[
  \mathbb{P}\bigl(|a\cdot X|\le|b\cdot X|\bigr)\le C\Bigl(\|b\|+\frac{1}{D_{K\sqrt n}(a)}\Bigr).
\]
\end{corollary}

\begin{proposition}[Failure at every $\sqrt n$ scale]
\label{prop:obstruction}
Let $\mu$ be nondegenerate, and suppose that $\mathbb{E}X_1^2=\infty$ or that $\mathbb{E}X_1^2<\infty$ and $\mathbb{E}X_1\ne0$. For all $K,C,c>0$ there are $n\ge1$, a unit vector $a\in\mathbb{R}^n$ and $b\in\mathbb{R}^n$ with
\[
  C\Bigl(\|b\|+\frac{1}{D_{K\sqrt n}(a)}+e^{-cK^2n}\Bigr)<\mathbb{P}\bigl(|a\cdot X|\le|b\cdot X|\bigr).
\]
\end{proposition}

Third, the bound already fails for a symmetric law with a finite first moment.

\begin{corollary}[An explicit centered law]
\label{cor:powerlaw}
The law with density $\tfrac34|x|^{-5/2}$ on $|x|\ge1$, and zero elsewhere, is a nondegenerate symmetric probability law with mean zero and infinite second moment. It does not satisfy relative anti-concentration~\eqref{eq:A}.
\end{corollary}

By Proposition~\ref{prop:obstruction} this law also violates the unrestricted conjecture~\eqref{eq:conj} with the LCD taken at $\gamma=K\sqrt n$, for every $K>0$.

\paragraph{What was known.} Table~\ref{tab:hyp} compares hypotheses. Theorem~7 of~\cite{krishnapursarkar2018}, due to Sodin, is~\eqref{eq:A} for symmetric sub-exponential laws. The authors single out ``the symmetry assumption which we were not able to get rid of''. Theorem~\ref{thm:main} removes both the symmetry and the exponential tail condition, and shows that the two remaining conditions are necessary.

\begin{table}[t]\papertablefit{1}
\centering
\caption{Hypotheses on the law $\mu$ in results of the form~\eqref{eq:A}. Rows marked KS are from~\cite{krishnapursarkar2018}. The factor multiplies $\|b\|$ in the small-$\|b\|$ regime, with $\ell=\log(1/\|b\|)$.}
\label{tab:hyp}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Law $\mu$ & Factor \\
\midrule
KS, Thm.~1 & mean zero, sub-Gaussian & $\sqrt{\ell}$ \\
KS, Thm.~2 & mean zero, sub-exponential & $\ell$ \\
KS, Thm.~3 & symmetric log-concave density & none \\
KS, Thm.~7 (Sodin) & symmetric, sub-exponential & none \\
Theorem~\ref{thm:main} & mean zero, finite variance & none \\
\bottomrule
\end{tabular}
\end{table}

Theorem~3 of~\cite{krishnapursarkar2018}, and its Corollaries~4 and~5 for certain mixtures with finite variance, need no LCD term at all; we do not improve them.

\paragraph{Method.} Sodin's proof tilts the law of $X$ by an exponential weight in $b\cdot X$, which requires exponential moments. We use the weight $1+T^2$ with $T=v\cdot X$ and $v=b/\|b\|$, which needs only two moments and still makes the shells $|T|\approx2^k$ summable. Centering bounds each derivative term that the weight creates in the Fourier transform by the quantity that measures decay, so the argument never divides by a factor of the transform and is unaffected when some factors vanish. The dyadic sum is Sodin's, and the lattice estimate adapts the separation argument of Friedland and Sodin~\cite{friedlandsodin2007}. Figure~\ref{fig:architecture} is a proof map.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/proof_architecture.png}
\caption{Proof map. The upper row is the sufficiency argument and the lower row the necessity argument.}
\label{fig:architecture}
\end{figure}

\section{The Weighted Small-Ball Estimate}
\label{sec:smallball}

Write $e(x)=e^{2\pi i x}$. The formal proof works with a product measure, which loses no generality.

\begin{lemma}[Product form]
\label{lem:product}
Let $X_1,\dots,X_n$ be independent random variables on a probability space, each with law $\mu$. For all $a,b\in\mathbb{R}^n$,
\[
  \mathbb{P}\bigl(|a\cdot X|\le|b\cdot X|\bigr)=\mu^{\otimes n}\{x:|a\cdot x|\le|b\cdot x|\}.
\]
\end{lemma}

\begin{proof}
Independence and the common law say that $X$ has law $\mu^{\otimes n}$. The set on the right is closed, hence measurable.
\end{proof}

Fix a nondegenerate $\mu$ with mean zero and $\sigma^2=\mathbb{E}X_1^2<\infty$. For unit vectors $a,v\in\mathbb{R}^n$ put $S=a\cdot X$ and $T=v\cdot X$. For real $t$ let
\[
  \varphi_j=\mathbb{E}\,e(ta_jX_j),\qquad u_j=1-|\varphi_j|^2,\qquad U(t)=\sum_{j=1}^n u_j .
\]

\begin{lemma}[Centering bound]
\label{lem:centering}
With $A=1+\sigma^2(\sqrt e+4)$, for all real $t$,
\[
  \bigl|\mathbb{E}[(1+T^2)e(tS)]\bigr|\le A\,e^{-U(t)/4}.
\]
\end{lemma}

\begin{proof}
Since $\mathbb{E}X_j=0$, the Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:center}
\begin{aligned}
  \bigl|\mathbb{E}X_je(ta_jX_j)\bigr|
  &=\bigl|\mathbb{E}X_j\bigl(e(ta_jX_j)-\varphi_j\bigr)\bigr|\\
  &\le\sigma\sqrt{1-|\varphi_j|^2}=\sigma\sqrt{u_j}.
\end{aligned}
\end{equation}
Also $|\varphi_j|=\sqrt{1-u_j}\le e^{-u_j/2}$. Expand $1+T^2$ and use independence.

The constant term is $\prod_j\varphi_j$, of modulus at most $e^{-U/2}$. The diagonal terms $v_j^2X_j^2$ contribute at most
\[
  \sigma^2\sum_jv_j^2e^{-(U-u_j)/2}\le\sigma^2e^{(1-U)/2},
\]
because $u_j\le1$ and $\|v\|=1$. For $j\ne k$, \eqref{eq:center} applies to both coordinates, so the off-diagonal terms contribute at most
\begin{align*}
  \sum_{j\ne k}|v_jv_k|\,\sigma^2&\sqrt{u_ju_k}\,e^{-(U-u_j-u_k)/2}\\
  &\le\sigma^2e^{1-U/2}\Bigl(\sum_j|v_j|\sqrt{u_j}\Bigr)^2\le\sigma^2U e^{1-U/2}.
\end{align*}
Finally $Ue^{-U/4}\le4/e$. Adding the three bounds and taking out $e^{-U/4}$ gives the claim.
\end{proof}

Next we bound $e^{-U/4}$ by an average of Gaussian functions of a lattice distance. Let $X_1'$ be an independent copy of $X_1$ and $Y=X_1-X_1'$. Since $\mu$ is nondegenerate, there is $l>0$ with
\[
  p:=\mathbb{P}(|Y|\ge l)>0 .
\]
Let $\mathbb{E}_*$ be expectation conditional on $|Y|\ge l$, and write $d(x)=\mathrm{dist}(xa,\mathbb{Z}^n)$ for real $x$.

\begin{lemma}[Averaging]
\label{lem:averaging}
For all real $t$, $e^{-U(t)/4}\le\mathbb{E}_*\,e^{-2p\,d(tY)^2}$.
\end{lemma}

\begin{proof}
We have $u_j=\mathbb{E}[1-\cos(2\pi ta_jY)]$. Since $1-\cos2\pi x=2\sin^2\pi x\ge8\,\mathrm{dist}(x,\mathbb{Z})^2$, summing over $j$ gives
\[
  U(t)\ge8\,\mathbb{E}\,d(tY)^2\ge8p\,\mathbb{E}_*d(tY)^2 .
\]
Jensen's inequality for the convex function $x\mapsto e^{-2px}$ finishes the proof.
\end{proof}

\begin{lemma}[Lattice distance on an interval]
\label{lem:lattice}
Let $D=D_\gamma(a)$ and $C_p=5\sqrt{2\pi/p}$. Then $D\ge\tfrac12$, and for every interval $I$ of length $L$,
\[
  \int_Ie^{-2p\,d(x)^2}\,dx\le C_p\Bigl(1+\frac{2L}{D}\Bigr)+L\,e^{-p\gamma^2/2}.
\]
\end{lemma}

\begin{proof}
If $0<t<\tfrac12$, then every $|ta_i|<\tfrac12$, so the nearest integer point to $ta$ is the origin and $d(t)=t>t/10$. Hence $D\ge\tfrac12$.

Divide $I$ into at most $1+2L/D$ intervals $J$ of length at most $D/2$; if $D=\infty$, take $J=I$. Let $0<z<\gamma/2$ and let $x,x'\in J$ satisfy $d(x),d(x')\le z$. Put $w=|x-x'|$ and suppose $w>0$. The triangle inequality gives $d(w)\le2z<\gamma$. Since $w<D$, the number $w$ is not admissible in Definition~\ref{def:lcd}, so $d(w)>w/10$ and $w<20z$. Therefore
\[
  \bigl|\{x\in J:d(x)\le z\}\bigr|\le20z\qquad(0<z<\gamma/2).
\]
Write $e^{-2pd^2}=\int_d^\infty4pz\,e^{-2pz^2}dz$ and integrate over $J$. The range $z<\gamma/2$ contributes at most
\[
  80p\int_0^\infty z^2e^{-2pz^2}dz=5\sqrt{\frac{2\pi}{p}}=C_p,
\]
and the range $z\ge\gamma/2$ at most $|J|e^{-p\gamma^2/2}$. Sum over the intervals $J$.
\end{proof}

Figure~\ref{fig:mechanism}A shows $d$ and $D_\gamma(a)$ for a rational direction.

\begin{proof}[Proof of Theorem~\ref{thm:smallball}]
Define $\mathcal{K}(x)=(\sin\pi x/\pi x)^2$ for $x\ne0$ and $\mathcal{K}(0)=1$, so that $\mathcal{K}(x)=\int_{-1}^1(1-|u|)e(ux)\,du$. It is nonnegative, and $\mathcal{K}(x)\ge4/\pi^2$ for $|x|\le\tfrac12$. Hence $\mathbf{1}_{|S|\le h}\le\tfrac{\pi^2}{4}\mathcal{K}(S/2h)$. Since $\mathbb{E}(1+T^2)$ is finite, Fubini's theorem and Lemmas~\ref{lem:centering} and~\ref{lem:averaging} give
\begin{align*}
  \mathbb{E}\bigl[(1+T^2)\mathbf{1}_{|S|\le h}\bigr]
  &\le\frac{\pi^2}{4}\int_{-1}^1\Bigl|\mathbb{E}(1+T^2)e\Bigl(\frac{uS}{2h}\Bigr)\Bigr|du\\
  &\le\frac{\pi^2}{4}A\,\mathbb{E}_*\!\int_{-1}^1e^{-2p\,d(uY/2h)^2}du .
\end{align*}
For fixed $Y$ substitute $x=uY/2h$, which runs over an interval of length $L=|Y|/h$. By Lemma~\ref{lem:lattice} the inner integral is at most
\[
  \frac{2h}{|Y|}C_p+\frac{4C_p}{D_\gamma(a)}+2e^{-p\gamma^2/2}.
\]
Since $|Y|\ge l$ under $\mathbb{E}_*$, the left side of~\eqref{eq:B} is at most
\[
  \frac{\pi^2}{2}A\Bigl(\frac{C_p}{l}h+\frac{2C_p}{D_\gamma(a)}+e^{-p\gamma^2/2}\Bigr).
\]
This is~\eqref{eq:B} with $c=p/2$ and $C=\tfrac{\pi^2}{2}A\max(C_p/l,2C_p,1)$.
\end{proof}

\section{Sufficiency and the \texorpdfstring{$\sqrt n$}{sqrt n} Scale}
\label{sec:sufficiency}

\begin{proposition}[Sufficiency]
\label{prop:sufficiency}
Every nondegenerate law with mean zero and finite second moment satisfies relative anti-concentration~\eqref{eq:A}.
\end{proposition}

\begin{proof}
Let $C,c$ be the constants of Theorem~\ref{thm:smallball}, and put $\varepsilon=\|b\|$ and $q=1/D_\gamma(a)+e^{-c\gamma^2}$.

If $b=0$, the event is $\{S=0\}$, which lies in $\{|S|\le h\}$ for every $h>0$. Let $h\to0$ in~\eqref{eq:B}, with any unit $v$, to get the bound $Cq$.

If $b\ne0$, let $v=b/\varepsilon$, so the event is $\{|S|\le\varepsilon|T|\}$. Split it along $E_0=\{|T|\le1\}$ and $E_k=\{2^{k-1}<|T|\le2^k\}$ for $k\ge1$. On $E_k$ the event forces $|S|\le2^k\varepsilon$, and $1+T^2\ge4^{k-1}$ when $k\ge1$. Using~\eqref{eq:B} with $h=2^k\varepsilon$ on each shell,
\begin{align*}
  \mathbb{P}(|S|\le\varepsilon|T|)
  &\le C(\varepsilon+q)+\sum_{k\ge1}4^{1-k}C(2^k\varepsilon+q)\\
  &=C\bigl(5\varepsilon+\tfrac73q\bigr).
\end{align*}
So~\eqref{eq:A} holds with $5C$ in place of $C$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/mechanism.png}
\caption{Two mechanisms. A: the distance $d(t)=\mathrm{dist}(ta,\mathbb{Z}^2)$ for $a=(3,4)/5$ and the threshold $\min(\gamma,t/10)$ with $\gamma=0.45$. The first crossing defines $D_\gamma(a)$, here $10/3\approx\val{lcd_demo}$ (attained at the lattice point $(2,3)$). B: for the power law of Corollary~\ref{cor:powerlaw} and the vectors of Section~\ref{sec:necessity} with $m=4096$ and $N=m^{10}$, the probabilities that $|a\cdot X|$ and $|b\cdot X|$ are at most $R$. Here $b\cdot X$ is typically much larger than $a\cdot X$ although $\|b\|=1/m$.}
\label{fig:mechanism}
\end{figure}

\begin{proof}[Proof of Corollary~\ref{cor:absorb}]
Let $\gamma=K\sqrt n$ with $K\ge\tfrac12$, and take $t=5\sqrt n$. Rounding each coordinate moves it by at most $\tfrac12$, so
\[
  \mathrm{dist}(ta,\mathbb{Z}^n)\le\frac{\sqrt n}{2}=\min\Bigl(\frac{\sqrt n}{2},\frac{t}{10}\Bigr)\le\min\Bigl(\gamma,\frac{t}{10}\Bigr).
\]
Hence $D_\gamma(a)\le5\sqrt n$. Let $C,c$ be constants for~\eqref{eq:A}. The function $\sqrt x\,e^{-cK^2x}$ is at most $(2ecK^2)^{-1/2}$ on $x>0$, so
\[
  e^{-c\gamma^2}=e^{-cK^2n}\le\frac{1}{K\sqrt{2ec}}\cdot\frac{1}{\sqrt n}\le\frac{5}{K\sqrt{2ec}}\cdot\frac{1}{D_\gamma(a)} .
\]
Insert this into~\eqref{eq:A}.
\end{proof}

\begin{proposition}[The exponential term is needed for small $\gamma$]
\label{prop:exp}
Let $X_i$ take the values $\pm1$ with equal probability. Then no constant $C$ satisfies
\[
  \mathbb{P}\bigl(|a\cdot X|\le|b\cdot X|\bigr)\le C\Bigl(\|b\|+\frac{1}{D_\gamma(a)}\Bigr)
\]
for all $n\ge1$, all unit $a\in\mathbb{R}^n$, all $b\in\mathbb{R}^n$ and all $\gamma>0$.
\end{proposition}

\begin{proof}
Let $a=(1,1,\sqrt2,\sqrt2)/\sqrt6$ and $b=0$. Since $\sqrt2$ is irrational, $a\cdot X=0$ exactly when $X_1+X_2=0$ and $X_3+X_4=0$, which has probability $\tfrac14$. No multiple $ta$ with $t>0$ is an integer point, again because $\sqrt2$ is irrational. So for every $M$ the continuous function $t\mapsto\mathrm{dist}(ta,\mathbb{Z}^n)$ has a positive minimum on $[\tfrac12,M]$. No $t<\tfrac12$ is admissible in Definition~\ref{def:lcd}, as in Lemma~\ref{lem:lattice}. Hence $D_\gamma(a)\to\infty$ as $\gamma\to0$, and the right side tends to zero.
\end{proof}

\section{Necessity}
\label{sec:necessity}

For all other laws, sums of $N$ copies outgrow $\sqrt N$.

\begin{lemma}[Spreading]
\label{lem:spreading}
Let $\mu$ be nondegenerate with $\mathbb{E}X_1^2=\infty$, or with $\mathbb{E}X_1^2<\infty$ and $\mathbb{E}X_1\ne0$. Then for every $R>0$,
\[
  \mathbb{P}\bigl(|X_1+\dots+X_N|\le R\sqrt N\bigr)\longrightarrow0\qquad(N\to\infty).
\]
\end{lemma}

\begin{proof}
Suppose first that $\mathbb{E}X_1^2<\infty$ and $m_1=\mathbb{E}X_1\ne0$. For $N|m_1|>R\sqrt N$, Chebyshev's inequality bounds the probability by
\[
  \frac{N\,\mathrm{Var}(X_1)}{(N|m_1|-R\sqrt N)^2}\longrightarrow0 .
\]

Now let $\mathbb{E}X_1^2=\infty$, and let $Y=X_1-X_1'$ as before. Then $\mathbb{E}Y^2=\infty$. Otherwise Fubini's theorem would give $\mathbb{E}(X_1-x)^2<\infty$ for some fixed $x$, hence $\mathbb{E}X_1^2<\infty$. Let $\varphi(s)=\mathbb{E}\,e(sX_1)$. As in Lemma~\ref{lem:averaging},
\[
  \frac{1-|\varphi(s)|^2}{s^2}\ge8\,\mathbb{E}\bigl[Y^2\mathbf{1}_{|sY|\le1/2}\bigr]\longrightarrow\infty\qquad(s\to0)
\]
by monotone convergence. The kernel $\mathcal{K}$ from Section~\ref{sec:smallball} gives
\[
  \mathbb{P}\bigl(|X_1+\dots+X_N|\le R\sqrt N\bigr)\le\frac{\pi^2}{4}\int_{-1}^1\Bigl|\varphi\Bigl(\frac{u}{2R\sqrt N}\Bigr)\Bigr|^Ndu .
\]
With $s=u/(2R\sqrt N)$ and $u\ne0$, the integrand is at most
\[
  \exp\Bigl(-\frac N2\bigl(1-|\varphi(s)|^2\bigr)\Bigr)=\exp\Bigl(-\frac{u^2}{8R^2}\cdot\frac{1-|\varphi(s)|^2}{s^2}\Bigr)\longrightarrow0 .
\]
It is also at most one, so dominated convergence finishes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:obstruction}]
Let $m\ge2$. Choose $R_m>0$ with
\[
  \mathbb{P}\Bigl(\frac{|X_1+\dots+X_m|}{\sqrt m}\le R_m\Bigr)\ge1-\frac1m .
\]
By Lemma~\ref{lem:spreading} choose $N$ with
\[
  \mathbb{P}\bigl(|X_1+\dots+X_N|\le mR_m\sqrt N\bigr)\le\frac1m .
\]
Let $n=m+N$. Let $a$ equal $m^{-1/2}$ on the first $m$ coordinates and zero on the rest. Let $b$ equal zero on the first $m$ coordinates and $(m\sqrt N)^{-1}$ on the other $N$. Then $\|a\|=1$ and $\|b\|=1/m$.

The two choices give $|a\cdot X|\le R_m<|b\cdot X|$ with probability at least $1-2/m$. On the other side, if $0<t<\sqrt m/2$ then every $|ta_i|<\tfrac12$, so $\mathrm{dist}(ta,\mathbb{Z}^n)=t>t/10$. Hence $D_\gamma(a)\ge\sqrt m/2$ for every $\gamma>0$. With $\gamma=K\sqrt n\ge K\sqrt m$,
\[
  C\Bigl(\|b\|+\frac{1}{D_\gamma(a)}+e^{-c\gamma^2}\Bigr)\le C\Bigl(\frac1m+\frac{2}{\sqrt m}+e^{-cK^2m}\Bigr).
\]
The right side tends to zero as $m\to\infty$ while $1-2/m$ tends to one. Any sufficiently large $m$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:sufficiency} is one direction. Conversely, suppose that~\eqref{eq:A} holds with constants $C,c$ and that the moment condition fails. Then $\mathbb{E}X_1^2=\infty$, or $\mathbb{E}X_1^2<\infty$ and $\mathbb{E}X_1\ne0$. Proposition~\ref{prop:obstruction} with $K=1$ contradicts~\eqref{eq:A} at $\gamma=\sqrt n$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:powerlaw}]
The density is even, and $\int_1^\infty\tfrac32x^{-5/2}dx=1$. Also $\mathbb{E}|X_1|=\int_1^\infty\tfrac32x^{-3/2}dx=3$, so the mean exists and is zero by symmetry. Finally $\mathbb{E}X_1^2=\int_1^\infty\tfrac32x^{-1/2}dx=\infty$. The law has no atoms, so it is nondegenerate, and Theorem~\ref{thm:main} applies.
\end{proof}

\section{Numerical Illustration}
\label{sec:numerics}

These computations are not part of any proof.

\paragraph{The centering bound.} For three centered two-point laws and four pairs $(a,v)$ we compared $|\mathbb{E}[(1+T^2)e(tS)]|$ with the sum of the three bounds in the proof of Lemma~\ref{lem:centering}, over a grid of values of $t$. In all $\val{fourier_trials}$ cases the sum was larger, and the quotient never exceeded the outward-rounded upper bound $\val{fourier_worst}$. In $\val{fourier_zeros}$ of these cases some factor $\varphi_j$ vanished.

\paragraph{A skewed law with finite variance.} Let $X_i=-1$ with probability $2/3$ and $X_i=2$ with probability $1/3$, a centered law that is not symmetric. For even $n$ we take $a$ with all entries $1/\sqrt n$, and $b$ proportional to the vector that is $+1$ on the first half and $-1$ on the second. With $\gamma=\sqrt n$, Table~\ref{tab:skew} lists rounded values of exact integer binomial sums over all atoms. Over $\val{skew_points}$ pairs $(n,\|b\|)$ the probability never exceeded the outward-rounded bound $\val{skew_worst}$ times $\|b\|+1/D_\gamma(a)$.

\begin{table}[t]\papertablefit{2}
\centering
\caption{The skewed two-point law with $\gamma=\sqrt n$. The second and third columns give $P=\mathbb{P}(|a\cdot X|\le|b\cdot X|)$ at $\|b\|=2^{-12}$ and $\|b\|=\tfrac14$. The last column is an outward-rounded upper bound on the largest value of $P/(\|b\|+1/D_\gamma(a))$ over the grid $\|b\|=2^{-i/2}$, $0\le i\le24$.}
\label{tab:skew}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $P$, $\|b\|=2^{-12}$ & $P$, $\|b\|=\tfrac14$ & $1/D_\gamma(a)$ & max.\ ratio \\
\midrule
$12$ & $\val{skew_floor_12}$ & $\val{skew_quarter_12}$ & $\val{skew_lcd_12}$ & $\val{skew_ratio_12}$ \\
$48$ & $\val{skew_floor_48}$ & $\val{skew_quarter_48}$ & $\val{skew_lcd_48}$ & $\val{skew_ratio_48}$ \\
$192$ & $\val{skew_floor_192}$ & $\val{skew_quarter_192}$ & $\val{skew_lcd_192}$ & $\val{skew_ratio_192}$ \\
$768$ & $\val{skew_floor_768}$ & $\val{skew_quarter_768}$ & $\val{skew_lcd_768}$ & $\val{skew_ratio_768}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The power law.} For the law of Corollary~\ref{cor:powerlaw} we use the vectors from the proof of Proposition~\ref{prop:obstruction} with $N=m^{10}$ and $\gamma=\sqrt{m+N}$, a choice made for this illustration only. Table~\ref{tab:heavy} gives lower and upper values for the probability, from numerical inversion of the characteristic function followed by a monotone sum over cells and outward rounding. The unrounded values differ by at most $\val{heavy_gap}$; these are floating-point estimates and not rigorous enclosures. The quotient grows with $m$. The table omits the term $e^{-c\gamma^2}\le e^{-cm}$.

\begin{table}[t]\papertablefit{3}
\centering
\caption{The power law with density $\tfrac34|x|^{-5/2}$ on $|x|\ge1$, with $N=m^{10}$. Here $P=\mathbb{P}(|a\cdot X|\le|b\cdot X|)$. Lower and upper endpoints are rounded outward, and the last column is the lower value of $P$ divided by $\|b\|+1/D_\gamma(a)$, rounded down.}
\label{tab:heavy}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & $P$, lower & $P$, upper & $\|b\|+1/D_\gamma(a)$ & quotient \\
\midrule
$16$ & $\val{heavy_low_16}$ & $\val{heavy_high_16}$ & $\val{heavy_rhs_16}$ & $\val{heavy_factor_16}$ \\
$256$ & $\val{heavy_low_256}$ & $\val{heavy_high_256}$ & $\val{heavy_rhs_256}$ & $\val{heavy_factor_256}$ \\
$4096$ & $\val{heavy_low_4096}$ & $\val{heavy_high_4096}$ & $\val{heavy_rhs_4096}$ & $\val{heavy_factor_4096}$ \\
$65536$ & $\val{heavy_low_65536}$ & $\val{heavy_high_65536}$ & $\val{heavy_rhs_65536}$ & $\val{heavy_factor_65536}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Scope, Limitations, and Prior Work}
\label{sec:scope}

\paragraph{Lean~4 verification.} The Lean~4 library proves 5 of 5 main results and 2 supporting declarations (7 of 7 compared declarations) in the kernel with the standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.sound}. The five main results are Theorems~\ref{thm:main} and~\ref{thm:smallball}, Corollaries~\ref{cor:absorb} and~\ref{cor:powerlaw}, and Proposition~\ref{prop:obstruction}; the two supporting declarations are Proposition~\ref{prop:sufficiency} (the sufficiency half of Theorem~\ref{thm:main}) and Lemma~\ref{lem:product} (the product-measure transfer). The Lean statements use $\mu^{\otimes n}$ on $\mathbb{R}^n$ and extended nonnegative values, so $D_\gamma(a)=\infty$ is covered. There Lemma~\ref{lem:product} takes sample spaces in the lowest type universe. The compared declarations assert that constants exist. The explicit constants in Section~\ref{sec:smallball} and in the proof of Corollary~\ref{cor:absorb}, Proposition~\ref{prop:exp}, the numerical values in Section~\ref{sec:numerics} and the reduction to $\|a\|=1$ in Section~\ref{sec:intro} belong to the paper only.

\paragraph{Supporting lemmas.}
Three lemmas have a different form in the Lean library. There Lemma~\ref{lem:centering} has $A=1+5e\sigma^2$, Lemma~\ref{lem:averaging} uses the event $l\le|Y|\le L$ with $p$ its probability, and Lemma~\ref{lem:lattice} has $C_p=160(1+1/p)$ for every $p>0$. As printed, these three are proved in the text. Lemma~\ref{lem:spreading} also has a private Lean proof in \texttt{Necessity.lean}, stated as a bound by any given $\delta>0$ for all large enough $N$, which is the same statement. None of the four is a compared declaration, and the Formal Verification Summary counts them as written.

\paragraph{Limitations.} The constants depend on the law, as in Theorem~7 of~\cite{krishnapursarkar2018}. They are not uniform over laws of variance one: a centered law placing mass $1-\varepsilon$ at $0$ and $\varepsilon/2$ at $\pm\varepsilon^{-1/2}$ has variance one, yet for the flat unit vector $a$ and $b=0$ we have $\mathbb{P}(a\cdot X=0)\ge(1-\varepsilon)^n\to1$ as $\varepsilon\to0$ at fixed $n$, while $D_\gamma(a)\ge\sqrt n/2$. We do not determine which laws admit a bound without the LCD term, and we do not treat coordinates with different laws. The rounding step for Corollary~\ref{cor:absorb} needs $K\ge\tfrac12$, and the range $0<K<\tfrac12$ is left unsettled here.

\paragraph{Prior work.} Rudelson and Vershynin~\cite[Theorem~4.2]{rudelsonvershynin2010} bound the concentration function of one linear form by its LCD. Krishnapur and Sarkar~\cite{krishnapursarkar2018} posed the relative question, proved the cases in Table~\ref{tab:hyp}, and included Sodin's argument, whose closing steps they call ``virtually identical'' to those of Friedland and Sodin~\cite{friedlandsodin2007}. S\"oze~\cite[Lemma~3]{soze2016} proved the bound $C/n$ for the pairs $(\beta_i,\alpha_i)=(1,i)$ and $((-1)^i,(-1)^i\,i)$. The lemma covers exchangeable variables with an absolutely continuous joint law and needs no moments, so the failure in Corollary~\ref{cor:powerlaw} depends on the choice of $a$ and $b$. Compared with the sources we read, this paper adds the weight $1+T^2$ with the centering bound~\eqref{eq:center}, and the converse in Section~\ref{sec:necessity}.

\paragraph{Literature scope.} A characterization of the laws satisfying~\eqref{eq:A}, or a counterexample to the unrestricted conjecture, was not found in the searches logged for this paper. OpenAlex and Semantic Scholar refused some requests with rate limits. We did not read lecture notes from 2016 by the first author of~\cite{krishnapursarkar2018}, because their site disallows automated access. We read only the parts of~\cite{rudelsonvershynin2010} and~\cite{soze2016} named in the bibliography.

\ifdim\columnwidth<\textwidth\newpage\fi
\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
\label{sec:data}

AI systems generated the proofs, manuscript prose, standalone figure scripts, and Lean~4 formalization, and carried out automated statement-fidelity checks. The human author defined the problem scope, operated the workflow, and curated the archive. No human mathematician has yet refereed the proof.

The Lean package, \texttt{compute.py}, and the figure scripts are archived at the companion page:
\begin{quote}\raggedright\footnotesize
\url{https://mathdiscoveries.org/results/arxiv-1612-09045-krishnapur-sarkar-anticoncentration}
\end{quote}
The formal proof is rebuilt and checked by
\begin{quote}\raggedright\footnotesize\ttfamily
lake build\\
lake build KrishnapurSarkarAnticoncentration.Sanity\\
lake build KrishnapurSarkarAnticoncentration.Verify\\
lake env lean \textbackslash\\
\hspace*{1.2em}KrishnapurSarkarAnticoncentration/Verify.lean
\end{quote}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Krishnapur\allowbreak{}Sarkar\allowbreak{}Anticoncentration} ($41$ public declarations axiom-checked in the sealed snapshot; $7$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $7$ of $12$ ($58\%$) proved in pure-kernel Lean~4; $5$ written.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 7/7 exact (automated check only). Witness module (Sanity.lean via KrishnapurSarkarAnticoncentration/receipt.json): 6 of 6 hypothesis-satisfiability checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($9$ definitions, $7$ theorem signatures), $6$ of $6$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/arxiv-1612-09045-krishnapur-sarkar-anticoncentration}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{4}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Exact moment condition & Lean Kernel & \texttt{Krishnapur\allowbreak{}Sarkar\allowbreak{}Anticoncentration.\allowbreak{}rel\allowbreak{}Anti\allowbreak{}Conc\_\allowbreak{}iff\_\allowbreak{}zero\allowbreak{}Mean\_\allowbreak{}finite\allowbreak{}Second\allowbreak{}Moment} \\
Theorem~\ref{thm:smallball}: Weighted small-ball estimate & Lean Kernel & \texttt{Krishnapur\allowbreak{}Sarkar\allowbreak{}Anticoncentration.\allowbreak{}small\allowbreak{}Ball\_\allowbreak{}second\allowbreak{}Moment\_\allowbreak{}bound} \\
Corollary~\ref{cor:absorb}: The $\sqrt n$ scale & Lean Kernel & \texttt{Krishnapur\allowbreak{}Sarkar\allowbreak{}Anticoncentration.\allowbreak{}rel\allowbreak{}Anti\allowbreak{}Conc\_\allowbreak{}sqrt\allowbreak{}Scale\_\allowbreak{}absorbs\_\allowbreak{}exp} \\
Proposition~\ref{prop:obstruction}: Failure at every $\sqrt n$ scale & Lean Kernel & \texttt{Krishnapur\allowbreak{}Sarkar\allowbreak{}Anticoncentration.\allowbreak{}rel\allowbreak{}Anti\allowbreak{}Conc\_\allowbreak{}sqrt\allowbreak{}Scale\_\allowbreak{}obstruction} \\
Corollary~\ref{cor:powerlaw}: An explicit centered law & Lean Kernel & \texttt{Krishnapur\allowbreak{}Sarkar\allowbreak{}Anticoncentration.\allowbreak{}symmetric\allowbreak{}Power\allowbreak{}Law\_\allowbreak{}refutes\_\allowbreak{}conjecture} \\
Lemma~\ref{lem:product}: Product form & Lean Kernel & \texttt{Krishnapur\allowbreak{}Sarkar\allowbreak{}Anticoncentration.\allowbreak{}rel\allowbreak{}Anti\allowbreak{}Conc\_\allowbreak{}i\allowbreak{}Indep\allowbreak{}Fun\_\allowbreak{}eq\_\allowbreak{}pi} \\
Lemma~\ref{lem:centering}: Centering bound & Written & Lean proves it with a larger constant; as printed, see the text \\
Lemma~\ref{lem:averaging}: Averaging & Written & Lean proves a bounded-band version; as printed, see the text \\
Lemma~\ref{lem:lattice}: Lattice distance on an interval & Written & Lean proves it with a larger constant; as printed, see the text \\
Proposition~\ref{prop:sufficiency}: Sufficiency & Lean Kernel & \texttt{Krishnapur\allowbreak{}Sarkar\allowbreak{}Anticoncentration.\allowbreak{}rel\allowbreak{}Anti\allowbreak{}Conc\_\allowbreak{}of\_\allowbreak{}zero\allowbreak{}Mean\_\allowbreak{}finite\allowbreak{}Second\allowbreak{}Moment} \\
Proposition~\ref{prop:exp}: The exponential term is needed for small $\gamma$ & Written & Not in Lean; see the text \\
Lemma~\ref{lem:spreading}: Spreading & Written & Private Lean proof in Necessity.lean, outside the compared declarations; also proved in the text \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\end{document}